\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Rank-two counterexamples to the Douglas-Reinbacher-Yau conjectures}}
\numberwithin{equation}{section}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\cExt}{\mathcal E\!xt}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\length}{length}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\QQ}{\mathbb Q}
\title{Rank-two counterexamples to the\\Douglas--Reinbacher--Yau conjectures}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip

\begin{abstract}
We give rank-two counterexamples to the Douglas--Reinbacher--Yau
existence conjecture on Calabi--Yau threefolds and to the fixed-rank
weak conjecture of Andreas and Curio. On the Gross--Popescu threefold
fibred by abelian surfaces of type $(1,8)$, we consider rank-two
sheaves with trivial determinant and second Chern number one on a
general fibre. For a reflexive sheaf in this class, slope semistability
for some polarization forces the hyperplane degree of the second Chern
class to be at least $57$. The conjectural numerical
conditions hold with third Chern class zero in every degree at least
$7$. From degree $32$ onwards, we realize each such integral second
Chern class, including its torsion component, by a torsion-free
sheaf with third Chern class zero that is slope stable for every
polarization. The obstruction for reflexive sheaves comes from the
unique saturated line subsheaf of nonnegative degree on the geometric
generic fibre. A separate application to a Jacobian fibration, assuming
the geometric results of Ce Shen, gives a counterexample with a
rational ample class to the formulation of Wu and Yau.
\end{abstract}

\section{Introduction}\label{sec:intro}

On a smooth threefold fibred by abelian surfaces, a reflexive sheaf
restricts to a vector bundle on a general fibre. A torsion-free sheaf
can be singular along a section and hence on every fibre. On the
Gross--Popescu threefold this distinction leads to different existence
results for the same Chern classes. The obstruction in rank two comes
from a line subsheaf on the fibre that imposes a lower bound on the
hyperplane degree of the second Chern class.

\paragraph{Conventions.}
Varieties are over $\CC$ unless otherwise specified. On a smooth
projective variety $M$ of dimension $n$, let $TM$ be its tangent
bundle and $K_M=\det((TM)^\vee)$ its canonical bundle. A locally free resolution of a coherent
sheaf $G$ defines $c_i(G)\in H^{2i}(M,\ZZ)$ and the rational
Chern character $\ch(G)=\sum_{i=0}^n\ch_i(G)$, with $\ch_i(G)$ in
degree $2i$. We identify top-degree classes with their integrals. For a closed subscheme $Z\subset M$ write
$\II_Z=\ker(\OO_M\to\OO_Z)$, suppressing the direct image along a
closed immersion. Write $\Pic(M)$ for the group of line bundles up
to isomorphism. We use additive notation for divisors and their line
bundles and write $G(D)=G\otimes\OO_M(D)$. In intersection products
a divisor denotes its first Chern class.

The dual is $G^\vee=\mathcal H\!om(G,\OO_M)$. A sheaf is reflexive
if the natural map $G\to G^{\vee\vee}$ is an isomorphism. For a
torsion-free sheaf of positive rank and an ample real divisor class
$P$, set
\begin{equation*}
 \det G=\left(\textstyle\bigwedge^{\rk G}G\right)^{\vee\vee},
 \qquad \mu_P(G)=\frac{c_1(G)\cdot P^{n-1}}{\rk G}\,.
\end{equation*}
We call $P$ a polarization. A torsion-free sheaf $G$ is slope
stable for $P$ if $\mu_P(L)<\mu_P(G)$ for every coherent subsheaf
$L\subset G$ with $0<\rk L<\rk G$. Semistability uses $\leq$. We may restrict to
saturated subsheaves, for which $G/L$ is torsion-free. Indeed,
saturation adds an effective divisor class, possibly zero, to $c_1(L)$.
In \cite[(1.1)--(1.2)]{DRY} the slope condition is introduced for
subbundles and extended to sheaves. We use the sheaf interpretation
above, allowing quotients that are not locally free. On complex
projective varieties coherent analytic and algebraic sheaves
correspond by
\cite[Th\'eor\`emes 2 and 3]{Serre}.

\paragraph{The conjectures.}
Let $M$ be a simply connected smooth projective threefold with
$K_M\simeq\OO_M$. Fix a rank $r\in\ZZ$, $r>1$, and prescribed
Chern classes $(0,c,d)$ with $c\in H^4(M,\ZZ)$ and $d\in\ZZ$.
For $c_1=0$, the hypotheses of the Douglas--Reinbacher--Yau
(DRY) conjecture \cite[Conjecture~1.1, (1.3)--(1.7)]{DRY} require
an ample real class $J$ such that
\begin{equation}\label{eq:dry}
 c=r\left(J^2+\frac{c_2(TM)}{24}\right)
 \quad\text{in }H^4(M,\RR),\qquad
 d<\frac{16\sqrt2}{3}\,rJ^3\,.
\end{equation}
Here $\ch_3=d/2$, so the left side of \cite[(1.5)]{DRY} is $d/4$.
The absolute bound $|d|\leq(2^{5/2}/3)rJ^3$ in \cite[(4.9)]{DRY}
uses a different normalization. All our examples have $d=0$ and
satisfy both bounds strictly.

We need only the assertion in \cite[(1.7)]{DRY} that a stable
reflexive sheaf of the specified rank and Chern classes exists for
some polarization, which may differ from $J$. The sentence following
(1.7) makes the stronger assertion for any prescribed polarization. We use the real ample cone as in \cite[\S4.1]{DRY}
and \cite[p.~3, (1.2)--(1.4)]{AC}. The weak conjecture of Andreas
and Curio \cite[p.~3, after (1.4)]{AC} retains only the equality in
\eqref{eq:dry} and asks for a stable $\mathrm{SU}(r)$ bundle with
second Chern class $c$, with the same $r$. Such a bundle is locally
free and has trivial determinant. Wu and Yau \cite[Conjecture~1]{WY}
require $J\in H^2(M,\QQ)$ in \eqref{eq:dry}. This restriction matters
for the examples below.

\paragraph{The Gross--Popescu threefold.}
Let $\PP^2_-\subset\PP^7$ be the projectivization of the negative
eigenspace of the involution $(z_i)\mapsto(z_{-i})$ on $\CC^8$, with
indices in $\ZZ/8\ZZ$. For general $y_0\in\PP^2_-$, take the small
resolution and abelian surface fibration of
\cite[Theorems~6.5 and 6.9, Remark~6.10]{GP},
\begin{equation}\label{eq:setup}
 \pi:X=V^1_{8,y_0}\longrightarrow Y=V_{8,y_0}\subset\PP^7,\qquad
 f:X\longrightarrow\PP^1\,.
\end{equation}
Set $H=c_1(\pi^*\OO_Y(1))$ and $A=c_1(f^*\OO_{\PP^1}(1))$.
For $c\in H^4(X,\ZZ)$, we call $A\cdot c$ the fibre degree and
$m(c)=H\cdot c$ the hyperplane degree. Write $[C]$ for the integral
cohomology class Poincar\'e dual to a curve $C$. Fix an exceptional
section $e_0$ and the strict transform $\ell$ of a ruling line
that avoids the nodes of $Y$ and lies in a translation scroll fibre.

\begin{theorem}\label{thm:bound}
Let $R$ be a rank-two reflexive sheaf on $X$ in \eqref{eq:setup}
with $\det R\simeq\OO_X$ and \mbox{$A\cdot c_2(R)=1$}.
If $R$ is slope semistable for some polarization, then
$H\cdot c_2(R)\geq57$.
\end{theorem}

\begin{theorem}\label{thm:dry}
On $X$ in \eqref{eq:setup}, every $c\in H^4(X,\ZZ)$ with
$A\cdot c=1$ and $7\leq m(c)\leq56$ satisfies \eqref{eq:dry} for
$r=2$ and $d=0$. The class $[e_0]+m[\ell]$ realizes each integer
degree $m$ in this interval. No rank-two reflexive sheaf with
$c_1=0$ and $c_2=c$ is slope semistable for any polarization,
regardless of $c_3$. Thus the threefold DRY conjecture and the
fixed-rank weak conjecture both fail.
\end{theorem}

\begin{theorem}\label{thm:tf}
Let $c\in H^4(X,\ZZ)$ on the threefold \eqref{eq:setup} satisfy
$A\cdot c=1$ and $H\cdot c\geq32$. There exists a rank-two
torsion-free sheaf $E$ on $X$, slope stable for every polarization,
with
\begin{equation*}
 \det E\simeq\OO_X,\qquad c_2(E)=c\ \text{in }H^4(X,\ZZ),
 \qquad c_3(E)=0\,.
\end{equation*}
\end{theorem}

For each $m\geq32$, Theorem~\ref{thm:tf} realizes all $64$ choices
of the torsion component in fibre degree one. Thus for
$32\leq m\leq56$ and each such class, the stable torsion-free locus
is nonempty and the semistable reflexive locus is empty for every
polarization.

\paragraph{A rational ample class.}
The fibre degree in our first example forces an irrational
coefficient in $J$. We give a separate criterion for a counterexample
over the rational ample cone. For a projective variety $M$,
$\operatorname{Nef}(M)$ denotes the cone of real divisor classes
having nonnegative degree on every curve.

\begin{theorem}\label{thm:rational}
Let $X'$ be a simply connected smooth projective threefold with
$K_{X'}\simeq\OO_{X'}$, equipped with a fibration $f':X'\to\PP^1$
whose geometric generic fibre is an abelian surface. Let $W$ be a
section and $F$ the fibre class. Suppose a divisor $\Theta$ satisfies
\begin{gather*}
 \Pic(X')=\ZZ\Theta\oplus\ZZ F,\qquad
 \operatorname{Nef}(X')=\RR_{\geq0}\Theta+\RR_{\geq0}F,\\
 \Theta^3=\Theta^2 F=2,\qquad \Theta\cdot W=0,\qquad
 c_2(TX')\cdot\Theta=8,\qquad c_2(TX')\cdot F=0\,.
\end{gather*}
Define the second Chern class and the auxiliary divisor class by
\begin{equation*}
 c=[W]+\Theta F,\qquad J=\tfrac12\Theta+\tfrac1{12}F\,.
\end{equation*}
Then $J$ is rational and ample, and \eqref{eq:dry} holds
with $r=2$ and $d=0$. No rank-two reflexive sheaf on $X'$ with
$c_1=0$ and $c_2=c$ is slope semistable for any polarization.
\end{theorem}

Shen's preprint \cite[Propositions~5.1 and 6.3, Theorem~9.1]{Shen}
supplies the geometric input for this application to the formulation
of Wu and Yau. Section~\ref{sec:rat} proves Theorem~\ref{thm:rational}
and identifies the results used from that construction. Theorems~\ref{thm:bound}--\ref{thm:tf} use only
the Gross--Popescu threefold.

\paragraph{Proof strategy and related work.}
Section~\ref{sec:geo} gives the threshold $7$ in \eqref{eq:dry}.
On an abelian surface there is a classical obstruction to a stable
bundle with trivial determinant and second Chern number one
\cite[\S4, after Theorem~2]{JM}. Section~\ref{sec:line} also deals
with strictly semistable restrictions. The unique saturated line
subsheaf of nonnegative degree descends, and the integral Picard
group forces its degree to be positive. Section~\ref{sec:bound}
first obtains $m\geq48$ and then uses an Euler characteristic
estimate to exclude degrees $48$ through $56$. This proves
Theorems~\ref{thm:bound} and~\ref{thm:dry}. We do not know whether
$57$ is sharp. Section~\ref{sec:tf} proves Theorem~\ref{thm:tf} by
choosing an exceptional section to prescribe the torsion component
of $c_2$.

Bak, Bouchard and Donagi \cite[\S3.1.2 and \S4, Theorem~1 and
footnote~4]{BBD} prove a related nonexistence theorem on a finite
quotient of $X$. They treat ranks four and five with fibre second
Chern number zero, third Chern number $\pm6$, polarizations near the
fibre ray and a semistability assumption on the singular fibres.
Our constraint holds on the entire ample cone of $X$ and uses only
the geometric generic fibre to find the line subsheaf. The surface
conjecture in \cite[Conjecture~1.2]{DRY} is a separate problem.

\section{The ample square on the Gross--Popescu threefold}\label{sec:geo}
We recall the geometry from \cite[\S6, especially Remark~6.10]{GP}
and \cite[p.~3]{Sch}. The threefold $Y$ is a complete intersection
of four quadrics with $64$ ordinary double points and no other
singularities. The resolution $X$ is the model \emph{after} flopping
the exceptional curves of $V^2_{8,y_0}$. It is smooth, projective and
simply connected, with $K_X\simeq\OO_X$
\cite[Theorem~1.4]{Pav}. The $64$ exceptional curves of $\pi$ are
sections of $f$. With $e_0$ as origin the smooth part of the
fibration is a group scheme \cite[Lemma~1.2]{Pav}. In particular
its geometric generic fibre is an abelian surface, with polarization
of type $(1,8)$ induced by $H$. For any exceptional section $e$,
the intersection numbers are
\begin{equation}\label{eq:table}
 H^3=H^2 A=16,\qquad A^2=0,\qquad
 (H\cdot e,A\cdot e)=(0,1),\quad (H\cdot\ell,A\cdot\ell)=(1,0)\,.
\end{equation}
Simple connectivity gives $H^1(X,\OO_X)=0$ by Hodge theory and
torsion-free $H^2(X,\ZZ)$ by the universal coefficient theorem.
Serre duality gives $H^2(X,\OO_X)=0$. The exponential sequence thus
identifies $\Pic(X)$ with $H^2(X,\ZZ)$. Since $h^{1,1}(X)=\dim H^1(X,\Omega_X^1)=2$,
 the dual pairings in \eqref{eq:table} give an integral basis.
Writing $\operatorname{Amp}(X)$ for the real ample cone, we obtain
\begin{equation}\label{eq:pic}
 \Pic(X)=\ZZ H\oplus\ZZ A,\qquad
 \operatorname{Amp}(X)=\{aH+bA\mid a,b\in\RR,\ a,b>0\}\,.
\end{equation}
Indeed, both generators are nef as pullbacks. Testing on $e$ and
$\ell$ forces both coefficients of a nef class to be nonnegative,
so the ample cone is the displayed interior. These classes exhaust
the K\"ahler cone as well, since any K\"ahler class pairs positively
with both curves. In particular $c_1=0$ implies trivial determinant.

The integral structure in degree four will be important. Denote by
$\mathcal E$ the set of exceptional sections and by $T_4$ the torsion
subgroup of $H^4(X,\ZZ)$. Gross and Pavanelli
\cite[Theorem~1.4]{Pav} give
\begin{equation}\label{eq:torsion}
 T_4\simeq(\ZZ/8\ZZ)^2,\qquad
 \mathcal E\xrightarrow{\ \sim\ }T_4,\qquad e\longmapsto[e]-[e_0]\,.
\end{equation}
In fact their group of order $64$ acts on the sections and its map
to $H^4(X,\ZZ)$ by these differences is injective with image $T_4$.
By Poincar\'e duality over $\QQ$ and \eqref{eq:pic}, an integral
class in degree four belongs to $T_4$ exactly when both its pairings
with $H$ and $A$ vanish.

On a smooth fibre the tangent and normal bundles of the fibre are
trivial, so $A\cdot c_2(TX)=0$. A general member $T$ of $|H|$
avoids the exceptional curves. With $u=H|_T$, its complete intersection
description in $\PP^6$ gives
\begin{equation*}
 c(TT)=\frac{(1+u)^7}{(1+2u)^4}=1-u+5u^2\,.
\end{equation*}
The normal line has first Chern class $u$, whence
$H\cdot c_2(TX)=\int_T(5u^2-u^2)=64$.

For $A\cdot c=1$ put $m=m(c)$. Pairing the rank-two equality in
\eqref{eq:dry} for $J=aH+bA$ with $A,H$ gives precisely
\begin{equation*}
 1=32a^2,\qquad m=32a^2+64ab+\frac{16}{3}\,.
\end{equation*}
The pairings suffice by Poincar\'e duality and \eqref{eq:pic}.
The positive choice of $a$ gives
\begin{equation}\label{eq:J}
 a=\frac{1}{\sqrt{32}},\qquad b=\frac{3m-19}{6}\,a\,.
\end{equation}
For integral $m$ this gives an ample class exactly when $m\geq7$.
The coefficient $a$ precludes rationality in the basis \eqref{eq:pic}.
Then $J^3=16a^2(a+3b)>0$, so $d=0$ satisfies the strict inequality.

\smallskip
\noindent\textit{An explicit counterexample.}
Take the classes and polarization
\begin{equation*}
 (r,c_1,c_2,c_3)=(2,0,[e_0]+32[\ell],0),\qquad
 J=\frac{1}{\sqrt{32}}\left(H+\frac{77}{6}A\right).
\end{equation*}
The two pairings of $c_2$ with $A$ and $H$ are $1$ and $32$,
and the upper bound on $d$ in \eqref{eq:dry} is $158/3$.
The contradiction in this example already follows from the weaker
bound $m\geq48$ in \eqref{eq:first}, independently of the estimate
for the Euler characteristic of a curve.

\section{A distinguished line on the generic fibre}\label{sec:line}
We use two facts about saturated subsheaves. On a smooth variety a
saturated rank-one subsheaf of a reflexive sheaf is invertible.
Indeed, at points of codimension at least two the middle term has
depth at least two and the torsion-free quotient has depth at least
one. The depth lemma gives depth at least two for the kernel.
It is therefore reflexive. A regular local ring is factorial, so
rank-one reflexive sheaves here are invertible \cite[Tags 0AVT and 0EBM]{Stacks}. Also, a
saturated subsheaf is determined by its generic subspace. It is the
intersection of that subspace with the ambient sheaf inside the
generic stalk.

For a coherent sheaf $F$ on a projective scheme put
$h^i(F)=\dim H^i(F)$ and $\chi(F)=\sum_{i\geq0}(-1)^ih^i(F)$.
We distinguish global extension groups $\Ext^i$ from the sheaves
$\cExt^i$ of local extensions. Over an algebraically closed field
other than $\CC$, Chern classes and intersection products are taken
in the Chow ring, and integration means the degree of a zero-cycle.

\begin{lemma}\label{lem:surface}
Let $S$ be an abelian surface over an algebraically closed field of
characteristic zero, with ample class $h$. Let $B$ be a rank-two
vector bundle with $\det B\simeq\OO_S$ and $\deg c_2(B)=1$.
Then $B$ has exactly one saturated line subsheaf $L$ with
$c_1(L)\cdot h\geq0$. This line bundle is nontrivial.
\end{lemma}

\begin{proof}
Suppose first that $B$ is slope stable. For every algebraically
trivial line bundle $P\in\widehat S=\Pic^0(S)$, stability implies
$H^0(B\otimes P)=0$. Serre duality, $K_S\simeq\OO_S$ and
$B^\vee\simeq B$ give $H^2(B\otimes P)=0$. Since $TS$ is trivial,
Riemann--Roch gives $\chi(B\otimes P)=-1$, hence $h^1(B\otimes P)=1$.

Let $p,q$ be the projections of $S\times\widehat S$ to its first and
second factors and $\mathcal P$ the normalized Poincar\'e bundle.
Mukai's equivalence \cite[Theorem~2.2]{Mu} on bounded derived
categories of coherent sheaves sends $B$ to
\begin{equation*}
 \Phi(B)=\mathbf R q_*(p^*B\otimes\mathcal P)\simeq N[-1]
\end{equation*}
for a line bundle $N$ on $\widehat S$. Indeed, the family is flat over
the smooth base and the fibre cohomology dimensions just computed
are constant. Grauert's theorem \cite[III, Corollary~12.9]{Ha}
therefore gives a line bundle in degree one only.
For objects $U,V$ of either bounded derived category, the Euler
pairing is $\chi(U,V)=\sum_{i\in\ZZ}(-1)^i\dim\operatorname{Hom}(U,V[i])$.
An equivalence preserves it.
The simultaneous shifts cancel, giving the contradiction
\begin{equation*}
 -4=\int_S\ch(B^\vee)\ch(B)=\chi(B,B)
    =\chi(N,N)=\chi(\OO_{\widehat S})=0\,.
\end{equation*}
Here the codimension-two term of each of $\ch(B^\vee)$ and $\ch(B)$
has degree $-1$, and each rank is two.

Failure of stability gives a saturated line of nonnegative degree.
If there were two distinct such lines $L_1,L_2$, they would be
generically independent. Their determinant gives a nonzero section
of $(L_1\otimes L_2)^\vee$, a bundle of nonpositive degree.
Its zero divisor must be empty by ampleness. Thus
$B\simeq L_1\oplus L_1^\vee$, which would give
$\deg c_2(B)=-c_1(L_1)^2=-2\chi(L_1)$, an even integer.

Finally, if the saturated line were trivial, its quotient would be
a rank-one torsion-free sheaf with trivial double dual, hence the
ideal of a finite subscheme. Its length is $\deg c_2(B)=1$ by the
ideal sequence, so the quotient is $\II_z$ for a point $z\in S$. The map
$\Ext^2(\OO_z,\OO_S)\to\Ext^2(\OO_S,\OO_S)$ is an isomorphism by
Serre duality, since its dual is evaluation of constants at $z$.
The ideal sequence now gives a surjection
$\Ext^1(\OO_S,\OO_S)\to\Ext^1(\II_z,\OO_S)$.
Every such extension splits locally at $z$, being pulled back from
a locally split extension. But $\OO_{S,z}\oplus\II_{z,z}$ is not
free over the regular local ring of dimension two. This contradicts
local freeness of $B$.
\end{proof}

We formulate the descent step for both threefolds. The only
polarization on the surface used in this step is the restriction of
a divisor from the total space.

\begin{prop}\label{prop:line}
Let $g:M\to\PP^1$ be a fibration of a smooth projective complex
threefold with geometric generic fibre an abelian surface. Let $B_0$
be the fibre class. Assume $\Pic(M)=\ZZ L\oplus\ZZ B_0$ and that
$L$ restricts to an ample class on the geometric generic fibre.
For a rank-two reflexive sheaf $R$ with trivial determinant and
$B_0\cdot c_2(R)=1$, there are integers $x\geq1$ and $y$ and a
closed subscheme $Z\subset M$ of dimension at most one such that,
with $D=xL+yB_0$, there is an exact sequence
\begin{equation}\label{eq:sat}
 0\longrightarrow\OO_M(D)\longrightarrow R
   \longrightarrow\II_Z(-D)\longrightarrow0\,.
\end{equation}
\end{prop}

\begin{proof}
Put $K=\CC(\PP^1)$ and let $\overline K$ be an algebraic closure.
Write $S=M\times_{\PP^1}\operatorname{Spec}\overline K$.
A reflexive sheaf on a smooth threefold is locally free away from
finitely many points by the depth criterion and the
Auslander--Buchsbaum formula. After shrinking the base we therefore
have a vector bundle on a smooth family of surfaces. Its restriction
$B=R|_S$ has trivial determinant and $\deg c_2(B)=B_0\cdot c_2(R)=1$.
Indeed, on a fibre $S_t$ of this smooth family, Riemann--Roch gives
$\deg c_2(R|_{S_t})=2\chi(\OO_{S_t})-\chi(R|_{S_t})$.
Both Euler characteristics are constant by flatness, and on a closed
fibre the degree is $B_0\cdot c_2(R)$.

Apply Lemma~\ref{lem:surface} with $h=L|_S$. Both $B$ and $h$ are
defined over $K$, so uniqueness makes the saturated subsheaf invariant
under $\operatorname{Gal}(\overline K/K)$. We descend its generic
subspace. Put $K_0=\CC(M)$. Geometric integrality implies that
$K_0\otimes_K K'$ is a domain for each finite extension
$K'\subset\overline K$ of $K$, hence a field since it is finite over
$K_0$. Their union is the function field
$K_0\otimes_K\overline K$ of $S$. Its invariant field is $K_0$,
as every element lies in such a tensor product for a finite Galois
extension. In a $K_0$-basis of the generic stalk of $R$, the line
has coordinates $[0:1]$ or $[1:w]$ with $w$ invariant. Thus it comes
from a one-dimensional $K_0$-subspace.

Intersect this subspace with $R$ inside its generic stalk.
Locally the intersection is a submodule of a finite module over
a Noetherian ring, and intersection commutes with localization.
It gives a coherent saturated subsheaf, hence a line bundle.
Its quotient remains torsion-free on $S$. Indeed, a finite
torsion-free module over a domain embeds into a finite free module
by clearing denominators, and pullback to $S$ is flat. Thus the
restricted line is saturated with the prescribed generic subspace
and equals the line of Lemma~\ref{lem:surface}.

Write the descended line as $\OO_M(xL+yB_0)$. Its degree on $S$
against $h$ is $xL^2B_0\geq0$. Since $L^2B_0>0$, we have $x\geq0$.
If $x=0$, the line is pulled back from the base and restricts
trivially, contrary to Lemma~\ref{lem:surface}. Finally the quotient
embeds into its double dual $\OO_M(-D)$, determined by the determinant.
Twisting by $D$ gives an ideal in $\OO_M$ with quotient supported
in codimension at least two. This proves \eqref{eq:sat}.
\end{proof}

\section{The lower bound and the counterexamples}\label{sec:bound}
For a subscheme $Z$ of dimension at most one, let $[Z]$ be the
class of its one-dimensional cycle, weighted by lengths at the
generic points. In particular $[Z]=0$ for a finite scheme.
For $M=X$ or $M=X'$ as in Theorem~\ref{thm:rational}, we use
\begin{equation}\label{eq:cycle}
 \ch_2(\OO_Z)=[Z]\quad\text{in } H^4(M,\QQ)\,.
\end{equation}
Indeed, $\OO_Z$ has rank and first Chern class zero by its support.
For a very ample divisor $P$, the coefficient of $n$ in
$\chi(\OO_Z(nP))$ is $P\cdot\ch_2(\OO_Z)$ by Riemann--Roch on $M$.
It is also $P\cdot[Z]$ by a general hyperplane cut, with the
generic multiplicities of the curve components. The cut avoids
isolated and embedded points. Since the divisor classes span
$H^2(M,\QQ)$ by the exponential sequence and Serre duality, very
ample classes span it as well. Poincar\'e duality gives \eqref{eq:cycle}.
Section~\ref{sec:tf} will require a separate integral calculation.

On $X$ the small resolution gives an additional estimate, including
when $Z$ has contracted components.

\begin{lemma}\label{lem:curve}
For any such $Z\subset X$ and $s=H\cdot[Z]$ one has
\begin{equation}\label{eq:chi}
 \chi(\OO_Z)\geq\frac{3s-s^2}{2}\,.
\end{equation}
\end{lemma}

\begin{proof}
First we show $R^1\pi_*\OO_Z=0$. The normality of $Y$ gives
$\pi_*\OO_X=\OO_Y$. Its complete intersection Koszul resolution
has terms $\OO_{\PP^7}(-2i)^{\oplus\binom4i}$ in degrees $-i$
for $0\leq i\leq4$, so $H^2(Y,\OO_Y)=0$ by the cohomology of line
bundles on projective space. The low-degree Leray sequence gives
\begin{equation*}
 0=H^1(X,\OO_X)\longrightarrow H^0(Y,R^1\pi_*\OO_X)
    \longrightarrow H^2(Y,\OO_Y)=0\,.
\end{equation*}
Since $R^1\pi_*\OO_X$ is supported at the nodes, it vanishes.
For any coherent sheaf $G$ on $X$, we have $R^q\pi_*G=0$ for $q\geq2$.
Indeed, in a relative projective embedding over an affine open,
choose two hyperplanes with no common zero on a given closed fibre,
which has dimension at most one.
Properness allows us to shrink to an affine neighbourhood where
their complements cover the inverse image. Both opens and their
intersection are affine, which gives the vanishing there. Applying the ideal
sequence of $Z$ now gives $R^q\pi_*\OO_Z=0$ for every $q>0$.

Let $U\subset Y$ be the scheme-theoretic image of $Z$, defined by
the kernel of $\OO_Y\to\pi_*\OO_Z$. The injection
$\OO_U\to\pi_*\OO_Z$ has cokernel supported at the nodes, since
$\pi$ is an isomorphism elsewhere. Hence
$\chi(\OO_Z)=\chi(\pi_*\OO_Z)\geq\chi(\OO_U)$. The linear coefficient
of the Hilbert polynomial of $U$ is $s$, since $\pi$ preserves
the generic lengths of noncontracted curves and the contracted
curves have $H$-degree zero. If $s=0$, the image is finite and
$\chi(\OO_U)\geq0$.

Suppose $s>0$. Let $B$ be the saturated homogeneous coordinate ring
of $U$ in $\PP^7$. A general linear form $l$ is a nonzerodivisor
on $B$, since saturation excludes the irrelevant ideal from the
associated primes. The quotient $B/lB$ surjects onto the homogeneous
coordinate ring $C$ of the hyperplane section, a finite scheme of
length $s$. This surjection amounts to saturating the hyperplane
ideal, which can decrease the Hilbert function in low degrees.
A further general linear form $l'$ is regular on $C$.
The standard graded Artinian ring $C/l'C$ has total dimension $s$
by taking first differences of the Hilbert function of $C$. Its
nonzero graded pieces start in degree zero and have no gaps, since
it is generated in degree one. Consequently, for $j\geq0$,
$\dim C_j=\sum_{i=0}^j\dim(C/l'C)_i\geq\min(j+1,s)$. For large integers $n$ this yields
\begin{equation*}
 sn+\chi(\OO_U)=\dim B_n=\sum_{j=0}^n\dim(B/lB)_j
 \ \geq\ \sum_{j=0}^n\min(j+1,s)=sn+\frac{3s-s^2}{2}\,.
\end{equation*}
The argument also covers embedded points and nonreduced curves.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Write $m=H\cdot c_2(R)$ and take the sequence \eqref{eq:sat} of
Proposition~\ref{prop:line} with $(M,L,B_0)=(X,H,A)$, using
\eqref{eq:pic}. Additivity of the Chern character
gives $c_2(R)=[Z]-D^2$ in rational cohomology, by
\eqref{eq:cycle}. By \eqref{eq:pic} we may scale the polarization
to $H+tA$ with $t>0$. Semistability gives
\begin{equation*}
 0\geq D\cdot(H+tA)^2=16(x+y+2tx)\,.
\end{equation*}
Since $x\geq1$ and $x,y$ are integers, $y\leq-x-1$. Nefness of $H$
and \eqref{eq:table} imply
\begin{equation}\label{eq:first}
 0\leq s=H\cdot[Z]=m+16x^2+32xy\leq m-16x^2-32x\,.
\end{equation}
In particular $m\geq48$. This already excludes the explicit example
of Section~\ref{sec:geo}. If $m\leq56$, the last inequality forces
$x=1$, and the middle expression excludes $y\leq-3$. Consequently
\begin{equation}\label{eq:small}
 D=H-2A,\qquad s=m-48\in\{0,\ldots,8\},\qquad
 A\cdot[Z]=1+A\cdot D^2=17\,.
\end{equation}

On a threefold with trivial canonical bundle, Riemann--Roch gives
$\chi(R)=c_3(R)/2$ for $c_1(R)=0$ and
$\chi(\OO_Z(-D))=\chi(\OO_Z)-D\cdot[Z]$. Serre duality cancels the
Euler characteristics of $\OO_X(D)$ and $\OO_X(-D)$ in
\eqref{eq:sat}. Lemma~\ref{lem:curve} and \eqref{eq:small} now give
\begin{equation*}
 \frac{c_3(R)}{2}=D\cdot[Z]-\chi(\OO_Z)
 \leq s-34-\frac{3s-s^2}{2}
 =\frac{s^2-s-68}{2}<0\,.
\end{equation*}
This is impossible for a rank-two reflexive sheaf on a smooth
projective threefold. Indeed, by \cite[Lemma~2.1(1)]{GK},
$c_3(R)=\length\cExt^1_X(R,\OO_X)\geq0$.
For our determinant this also follows by dualizing a locally free
resolution of length at most one, available by reflexivity and
Auslander--Buchsbaum. The derived dual has degree-six character
$-\ch_3(R)$, whereas its cohomology sheaves are $R^\vee\simeq R$
in degree zero and the finite length sheaf $\cExt^1_X(R,\OO_X)$ in
degree one. Comparing degrees gives the stated identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dry}]
The threefold has the required topology and canonical bundle by
Section~\ref{sec:geo}. For $c=[e_0]+k[\ell]$, \eqref{eq:table} gives
$(A\cdot c,H\cdot c)=(1,k)$. For every integral class with these
pairings and $7\leq k\leq56$, equation~\eqref{eq:J} verifies both
numerical hypotheses with $d=0$. Any sheaf in the proposed
conclusion has trivial determinant by \eqref{eq:pic} and would
contradict Theorem~\ref{thm:bound}. A vector bundle is reflexive, so
the same argument excludes the bundle required by the weak conjecture.
\end{proof}

\section{Realizing every integral class in high degree}\label{sec:tf}
The hyperplane and fibre degrees determine a class only modulo
torsion. Our construction first fixes those degrees, then uses
\eqref{eq:torsion} to choose a section. We need an integral calculation
because \eqref{eq:cycle} cannot detect the effect of this choice.

\begin{lemma}\label{lem:integral}
Let $i:C_0\hookrightarrow M$ be a smooth connected curve in a smooth
complex projective threefold, and let $L_0$ be a line bundle on $C_0$.
Then
\begin{equation*}
 c_1(i_*L_0)=0\quad\text{in }H^2(M,\ZZ),\qquad c_2(i_*L_0)=-[C_0]\quad\text{in }H^4(M,\ZZ)\,.
\end{equation*}
A sheaf supported at finitely many points has $c_1=c_2=0$.
\end{lemma}

\begin{proof}
The positive Chern classes of $i_*L_0$ vanish on $M\setminus C_0$,
so they lift to relative cohomology. The normal bundle is complex
of rank two. Excision and the integral Thom isomorphism
\cite[Proposition~73.2]{Miller} give
\begin{equation*}
 H^q(M,M\setminus C_0,\ZZ)\simeq H^{q-4}(C_0,\ZZ)\,.
\end{equation*}
In degree four the image of the generator for the complex orientation
is $[C_0]$. Thus $c_1=0$ and $c_2=b[C_0]$ for some $b\in\ZZ$.
For an ample integral divisor $P$, compare the coefficient of $n$
in $\chi(M,(i_*L_0)(nP))=\chi(C_0,L_0\otimes i^*\OO_M(nP))$.
Riemann--Roch on $M$ gives $-bP\cdot C_0$, and on $C_0$ it gives
$P\cdot C_0>0$. Thus $b=-1$. For points the Thom shift is six,
so the relative groups in degrees two and four both vanish.
\end{proof}

\begin{lemma}\label{lem:rulings}
For any integer $k\geq0$, one can choose $k$
pairwise disjoint ruling lines in a single translation scroll fibre,
all disjoint from the exceptional sections.
\end{lemma}
\begin{proof}
By \cite[p.~3, Proposition~1.3 and the preceding description]{Pav},
such a scroll is swept out by lines joining $p$ to $p+\rho$ on
an elliptic normal curve $B\subset\PP^7$ of degree eight, for fixed
$\rho\in B\setminus\{0\}$. Any set of at most four distinct points
of $B$ is linearly independent in projective space. Indeed, for their
sum $D$ the line bundle $\OO_B(1)(-D)$ has positive degree, hence
vanishing first cohomology, so the points impose independent conditions
on the complete hyperplane series. Two lines with disjoint endpoint
sets are therefore disjoint, and distinct lines sharing one endpoint
meet only there. Each point off $B$ excludes at most one ruling,
and a point of $B$ lies on at most two. We may thus successively
avoid all $64$ nodes and all endpoints used earlier. The strict
transforms avoid the exceptional sections and remain disjoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tf}]
Fix $c$ as in the theorem and write
\begin{equation*}
 m=H\cdot c=16j+k,\qquad j\geq2,\qquad 0\leq k\leq15
\end{equation*}
with $j,k\in\ZZ$. Choose $j$ distinct smooth fibres $S_i$ and,
for $1\leq i\leq j$, a general hyperplane section $C_i$ of $S_i$.
The system is base point free and ample. Bertini's theorem and
connectedness give a smooth integral curve of genus $1+H^2A/2=9$
by adjunction. Choose these hyperplane sections to avoid all $64$ points of
intersection with the exceptional curves on each fibre. Put
$C=\coprod_{i=1}^j C_i$.

\smallskip
\noindent\emph{The extension.}
We first construct a reflexive middle term in
\begin{equation}\label{eq:extension}
 0\longrightarrow\OO_X(-A)\longrightarrow R
   \longrightarrow\II_C(A)\longrightarrow0\,.
\end{equation}
Twisting by $-A$ identifies extension classes with the first group
in the following exact sequence from the ideal of $C$.
\begin{equation*}
 \Ext^1_X(\II_C,\OO_X(-2A))\longrightarrow
 \Ext^2_X(\OO_C,\OO_X(-2A))\longrightarrow H^2(X,\OO_X(-2A))\,.
\end{equation*}
The middle group is $H^0(C,\omega_C(-2A))$, with $\omega_C$ the
canonical bundle of $C$. Indeed, $C$ is a regular embedding of
codimension two. The local Koszul resolution gives just one nonzero
sheaf Ext, in degree two, equal to $\det N_{C/X}\otimes\OO_C(-2A)$,
where $N_{C/X}$ denotes the normal bundle. Adjunction gives
$\det N_{C/X}\simeq\omega_C$ since $K_X$ is trivial. The
local-to-global spectral sequence has only this one row, so the
global group in degree two is the space of sections above. Since $\OO_C(A)$ is trivial, each component contributes
nine dimensions. On the right, Serre duality gives
\begin{equation*}
 h^2(\OO_X(-2A))=h^1(\OO_X(2A))\leq4\,.
\end{equation*}
In fact, restrict $\OO_X(bA)$ to a smooth fibre for $b=1,2$.
Taking $S_1$ as that fibre gives the exact sequences
\begin{equation*}
 0\longrightarrow\OO_X((b-1)A)\longrightarrow\OO_X(bA)
 \longrightarrow\OO_{S_1}\longrightarrow0\,.
\end{equation*}
The bound follows from $h^1(\OO_{S_1})=2$ and $h^1(\OO_X)=0$.

The image of the map from $\Ext^1_X$ to $\Ext^2_X$ thus has
codimension at most four.
Vanishing identically on any given $C_i$ imposes nine conditions in
the middle group. Over $\CC$ finitely many proper linear subspaces
cannot cover the image, so we may choose an extension whose
section does not vanish identically on any component.

To see why this condition gives a reflexive sheaf, trivialize the
line bundles at a point $p\in C$ and put $T=\OO_{X,p}$. For a regular
sequence $u,v$ generating $I=\II_{C,p}$ the resolution
\begin{equation*}
 0\longrightarrow T\xrightarrow{\,(-v,u)\,}T^2
 \xrightarrow{\,(u,v)\,} I\longrightarrow0
\end{equation*}
identifies $\Ext^1_T(I,T)$ with $T/I$. The boundary map to
$\Ext^2_T(T/I,T)$ agrees with localization of the global boundary
map. Thus a lift $g\in T$ of the local value of the section
represents the extension, and pushing out the resolution gives
$R_p\simeq T^3/T(-v,u,g)$ up to sign in the last coordinate.
This module is free where the section is a unit. Off $C$ the
extension splits locally. The only possible nonfree stalks are
therefore at finitely many zeros of the section, and there the
presentation gives projective dimension at most one. Hence $R$ has
depth at least two at those points. It is torsion-free by
\eqref{eq:extension}, so it is reflexive.

\smallskip
\noindent\emph{Stability for every polarization.}
The determinant of $R$ is trivial. Write a polarization up to
positive scaling as $H+tA$, $t>0$. Consider any saturated line
$\OO_X(D)\subset R$, with $D=xH+yA$ and $x,y\in\ZZ$.
If its projection to $\II_C(A)$ is zero, it maps into $\OO_X(-A)$
and has negative slope. Otherwise a nonzero section of
$\OO_X(A-D)$ vanishes along $C$. Its divisor $B$ is effective and
nonzero. Restriction to a general fibre gives $-16x\geq0$.

If $x=0$, this section comes from $\OO_{\PP^1}(1-y)$, since
$f_*\OO_X=\OO_{\PP^1}$ by Stein factorization and geometric
integrality of the generic fibre. It vanishes at the $j$ distinct
points $t_i=f(C_i)$, hence $1-y\geq j$ and $y\leq-1$. If $x<0$,
the small map $\pi$ contracts no divisor. Thus $H^2\cdot B>0$
by the projection formula. This reads $16(1-x-y)>0$, so
$x+y\leq0$ by integrality. In both cases
$D\cdot(H+tA)^2=16(x+y+2tx)<0$ for every $t>0$.

\smallskip
\noindent\emph{Prescribing the integral class.}
Since $C$ is a disjoint union of smooth curves, Lemma~\ref{lem:integral}
and the ideal sequence twisted by $A$ give $c_2(\II_C(A))=[C]$.
The Whitney formula for \eqref{eq:extension} and $A^2=0$ now give
$c_2(R)=[C]$ integrally. Serre duality cancels the two line bundle
Euler characteristics, and $\OO_C(A)$ is trivial, so
$\chi(R)=-\chi(\OO_C)=8j$.

Take the union $\Gamma$ of $k$ lines from Lemma~\ref{lem:rulings},
using the empty scheme for $k=0$. Thus $\chi(\OO_\Gamma)=k$.
The pairings of $[C]$, $[\Gamma]$ and $[e_0]$ with $(A,H)$ are
$(0,16j)$, $(0,k)$ and $(1,0)$, respectively. It follows that
$c-[C]-[\Gamma]-[e_0]\in T_4$. Choose the exceptional section $e$
by \eqref{eq:torsion} so that
\begin{equation}\label{eq:lift}
 [e]-[e_0]=c-[C]-[\Gamma]-[e_0]\,.
\end{equation}
This choice requires no assumption about the differences of the
integral classes of the ruling lines.

\smallskip
\noindent\emph{The quotient.}
The sets $e,\Gamma,C$ are pairwise disjoint. Since $e\simeq\PP^1$
and $A\cdot e=1$, restriction of \eqref{eq:extension} gives
\begin{equation*}
 0\longrightarrow\OO_e(-1)\longrightarrow R|_e
 \longrightarrow\OO_e(1)\longrightarrow0\,.
\end{equation*}
Here $\OO_e(1)$ has degree one. The extension space $H^1(e,\OO_e(-2))$ is one-dimensional.
The split extension gives $R|_e\simeq\OO_e(1)\oplus\OO_e(-1)$.
Every nonzero class gives the Euler sequence up to scaling, with
middle term $\OO_e^{\oplus2}$. In either case there is a quotient
$R|_e\twoheadrightarrow\OO_e(-a)$ for some $a\in\{0,1\}$.
The map to $\II_C(A)$ also gives a surjection onto
$\OO_\Gamma(A)\simeq\OO_\Gamma$ since $\Gamma$ lies in one fibre.

Put $N=8j-1+a-k\geq16-1-15=0$. Choose $N$ distinct points
$p_1,\ldots,p_N$ outside $C\cup e\cup\Gamma$, taking no points when
$N=0$. Because the supports
are disjoint, these maps and arbitrary one-dimensional quotients
at the points give a surjection
\begin{equation}\label{eq:modification}
 R\twoheadrightarrow Q=\OO_e(-a)\oplus\OO_\Gamma
 \oplus\bigoplus_{i=1}^N\OO_{p_i}\,,
\end{equation}
where an empty sum is zero. Put $E=\ker(R\to Q)$. The support of $Q$
has codimension at least two. Thus $E$ is torsion-free with
$\det E\simeq\det R\simeq\OO_X$. Every rank-one subsheaf of $E$
is a subsheaf of $R$, so $E$ is stable for every polarization.
Lemma~\ref{lem:integral} and the Whitney formula now give, using
the choice of section in \eqref{eq:lift},
\begin{equation*}
 c_2(E)=c_2(R)-c_2(Q)=[C]+[e]+[\Gamma]=c\quad\text{in }H^4(X,\ZZ)\,.
\end{equation*}
Finally, Riemann--Roch gives
\begin{equation*}
 c_3(E)/2=\chi(E)=8j-(1-a)-k-N=0\,.\qedhere
\end{equation*}
\end{proof}

In particular, taking $j=2$ and $k=0$ and choosing $e$ by
\eqref{eq:lift} realizes the specific integral class $[e_0]+32[\ell]$
from Section~\ref{sec:geo}. For this class even the weaker obstruction
\eqref{eq:first} excludes semistable reflexive sheaves.

The inclusion $E\subset R$ induces $E^{\vee\vee}\simeq R$ because
both reflexive sheaves agree off a set of codimension at least two.
The section in the quotient explains the change in fibre degree.
On the geometric generic fibre $S$, the quotient is the residue
field at the point $z$ of $e$. At $z$, the kernel of a surjection
$\OO_{S,z}^{\,2}\to\kappa(z)$ is isomorphic to
$\OO_{S,z}\oplus\mathfrak m_z$, where $\mathfrak m_z$ is the maximal
ideal. The restriction of $E$ is therefore not locally free, and
Lemma~\ref{lem:surface} does not apply to it.

\clearpage
\section{The rational ample class in the Wu--Yau formulation}\label{sec:rat}

The factor $16$ in $H^2A$ accounts for the irrational coefficient
in \eqref{eq:J}. On a principally polarized abelian surface the
corresponding self-intersection is two. This changes both the
ample square and the degree bound obtained from the descended line.

\begin{proof}[Proof of Theorem~\ref{thm:rational}]
Use $X',\Theta,F,W$ as in the theorem. We have $F^2=0$ and
$F\cdot W=1$ since $F$ is a fibre class and $W$ is a section.
As in Section~\ref{sec:geo}, the exponential sequence identifies
$\Pic(X')$ with $H^2(X',\ZZ)$. The interior of the given nef cone
is the ample cone. Thus $J=\Theta/2+F/12$ is ample and rational.
The two pairings of $c=[W]+\Theta F$ are
$F\cdot c=1$ and $\Theta\cdot c=2$. On the other hand,
\begin{align*}
 2F\cdot\left(J^2+\frac{c_2(TX')}{24}\right)
   &=2\left(\frac24+0\right)=1\,,\\
 2\Theta\cdot\left(J^2+\frac{c_2(TX')}{24}\right)
   &=2\left(\frac24+\frac2{12}+\frac8{24}\right)=2\,.
\end{align*}
Poincar\'e duality proves the required equality in $H^4(X',\QQ)$.
Moreover $J^3=3/8$, so the bound in \cite[Conjecture~1]{WY} becomes
$d<4\sqrt2$, which holds for $d=0$.

Suppose $R$ is a rank-two reflexive sheaf on $X'$ with $c_1(R)=0$
and $F\cdot c_2(R)=1$. The restriction of $\Theta$ to the geometric
generic fibre is ample, since $\Theta+F$ is ample and $F$ restricts
trivially. Apply Proposition~\ref{prop:line} with
$(M,L,B_0)=(X',\Theta,F)$ and write $D=x\Theta+yF$.
Any polarization is a positive multiple of $\Theta+tF$ for $t>0$.
Semistability would imply
\begin{equation*}
 0\geq D\cdot(\Theta+tF)^2=2(x+y+2tx)\,,
\end{equation*}
so $x\geq1$ gives $y\leq-x-1$. Put $m'=\Theta\cdot c_2(R)$.
The quotient in \eqref{eq:sat}, formula~\eqref{eq:cycle} and
nefness of $\Theta$ give
\begin{equation*}
 0\leq\Theta\cdot[Z]=m'+2x^2+4xy
 \leq m'-2x^2-4x\leq m'-6\,.
\end{equation*}
Thus $m'\geq6$ is necessary. Our class has $\Theta\cdot c=2$.
\end{proof}

\paragraph{Application to Shen's Jacobian fibration.}
We spell out the external input to this example. In the notation
of Shen \cite[Propositions~4.2 and~5.1]{Shen}, take the compactified relative
degree-zero Jacobian over $\PP^1$ \emph{before} the flop, with its
zero section $W$ and theta divisor $\Theta$. The stated construction
gives a smooth projective threefold with trivial canonical bundle
and generic fibre a genus-two Jacobian. Proposition~6.3 and its
proof in \cite[pp.~11--13]{Shen} give simple connectivity and the
two tangent bundle pairings. The beginning of \cite[\S9.1]{Shen}
gives the integral Picard basis and the cubic intersections, and
\cite[Theorem~9.1 and its proof]{Shen} gives the nef cone and
$\Theta\cdot W=0$. Assuming these results of version~1, the preceding
theorem disproves the formulation of Wu and Yau even for $c_3=0$.
The deduction uses neither a projective embedding by $\Theta$ nor
the curve estimate of Lemma~\ref{lem:curve}.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify
calculations, and draft and revise the manuscript. The author takes full responsibility for the content
of this paper.

\clearpage
\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\end{document}